\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\pdftrailerid{}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\hypersetup{
  pdftitle={Marin's monodromy representation of the braid group of G(3,3,3) is faithful},
  pdfauthor={Peter Graham},
  pdfsubject={Generalized Krammer representations of complex braid groups},
  pdfkeywords={complex braid group, Krammer representation, Marin conjecture, G(3,3,3), linearity}
}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\UConf}{\mathrm{UConf}}

\title{Marin's monodromy representation of the braid group of $G(3,3,3)$ is faithful}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{First published December 16, 2026; revised December 17, 2026\\[2pt] \small Zenodo archive: \url{https://doi.org/10.5281/zenodo.25299521}\\
\small \href{https://github.com/6/clank-lab/tree/3552c4a673b678ad07ced020713d44ca6ddb799c/results/marin-krammer-g333/lean}{Lean development}}

\begin{document}
\maketitle

\begin{abstract}
We prove Marin's Conjecture~6.3 for the complex reflection group $G(3,3,3)$: for complex parameter $m \in \C \setminus \Q$, the nine-dimensional monodromy representation $R_m$ of its braid group $B(3,3,3)$ over formal Laurent series $\C((h))$ is faithful. Hence $B(3,3,3)$ is linear; linearity of $B(e,e,n)$ for other $e, n \ge 3$ remains open. From Corran and Picantin's four-generator presentation, we build a $9 \times 9$ matrix model over a two-parameter Laurent ring. Adapting Krammer's method to normal forms from Bessis and Corran, we set one parameter to zero and use a positivity invariant on the other to rule out kernel elements. Faithfulness is checked in Lean~4.

This work has not yet been reviewed by experts. The proofs, computations, Lean formalization and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}


\section{Introduction}

Generalizing the Lawrence--Krammer representation~\cite{Lawrence,Krammer2000,Bigelow,Krammer}, Marin~\cite[\S\S4, 6.1, Thms.~6.2, 7.1, Prop.~6.6, Conjs.~6.3, 7.2]{Marin} defined a monodromy representation $R_m$ for each finite complex reflection group $W$ and posed Conjecture~6.3: ``If $W$ admits only one conjugacy class of reflections, then $R$ is faithful for $m \notin \Q$.'' For $G(e,e,n)$ ($n \times n$ monomial matrices with $e$-th roots of unity of product~$1$), we prove Conjecture~6.3 for $G(3,3,3)$, the smallest non-Coxeter case with $n \ge 3$, giving a faithful $9$-dimensional representation. Thus $B(3,3,3)$ is linear---open in $B(e,e,n)$ ($e,n \ge 3$)~\cite[\S1.4.3, \S5.4, Conj.~5.4.1]{Neaime}---and $P(3,3,3)$ is residually torsion-free nilpotent and biorderable.

Let $W \subset \GL_n(\C)$ be generated by its set $\mathcal{R}$ of order-two reflections, with $X = \C^n \setminus \bigcup_{s \in \mathcal{R}} \ker(s - 1)$, $P(W) = \pi_1(X)$, $B(W) = \pi_1(X/W)$~\cite{BMR}, and linear forms $b_s$ with $\ker b_s = \ker(s-1)$. With $W$ permuting the basis $\{e_s\}_{s \in \mathcal{R}}$ of $V = \bigoplus \C e_s$ by conjugation, Marin defines
\begin{equation}\label{eq:residues}
  t_s e_s = m e_s, \qquad t_s e_r = e_{srs} - \alpha(s,r) e_s \quad (r \neq s),
\end{equation}
with $\alpha(s,r) = \#\{y \in \mathcal{R} : yry = s\}$. For formal $h$ and $\Omega = \frac{1}{i\pi}\sum_{s \in \mathcal{R}} t_s\,db_s/b_s$, $R_m : B(W) \to \GL_{|\mathcal{R}|}(\C((h)))$ is the $W$-equivariant monodromy of $dF = h\,\Omega F$ on $X \times V[[h]]$ descending to $X/W$.

Theorem~6.2 proves faithfulness for $ADE$ Coxeter groups and $m \notin \Q$ via Marin's Krammer identification, Krammer, Cohen--Wales~\cite{CW}, and Digne~\cite{Digne}. Proposition~6.6 covers odd $I_2(e)$, $e \ge 5$, outside a countable set; Conjecture~7.2 posits linearity and Theorem~7.1 for irreducible $B(W), P(W)$.

\begin{theorem}\label{thm:main}
Let $W = G(3,3,3)$ and let $R_m : B(3,3,3) \to \GL_9(\C((h)))$ be Marin's monodromy representation defined by~\eqref{eq:residues}. For every $m \in \C \setminus \Q$, the representation $R_m$ is faithful.
\end{theorem}

A group is linear if it embeds in $\GL_d(K)$ over a field $K$. Since $\C((h))$ is a field, Theorem~\ref{thm:main} shows $B(3,3,3)$ is linear (the linearity part of Marin's Conjecture~7.2 for $G(3,3,3)$); embedding its countably generated entry field into $\C$ gives $B(3,3,3) \hookrightarrow \GL_9(\C)$. By Marin's Theorem~7.1, faithfulness of $R_m$ implies $P(W)$ is residually torsion-free nilpotent and biorderable, giving Corollary~\ref{cor:group}.

\begin{corollary}\label{cor:group}
The complex braid group $B(3,3,3)$ is linear, and its pure braid group $P(3,3,3)$ is residually torsion-free nilpotent and biorderable.
\end{corollary}

Linearity was known for $B(e,e,2)$ (dihedral) and $B(2,2,n)$ (type $D_n$), leaving $B(e,e,n)$ ($e, n \ge 3$) open. Neaime constructed $9$- and $12$-dimensional Birman--Murakami--Wenzl (BMW) algebra representations $\rho_3, \rho_4$ of $B(3,3,3)$ and $B(4,4,3)$, suggested they match Marin's, and conjectured faithfulness. Marin noted that among Coxeter groups only $H_3, H_4$ remained open for Conjecture~6.3; to our knowledge, Conjecture~6.3 remains open for $H_3, H_4$, irrational $m$ outside Proposition~6.6 in odd $I_2(e)$ ($e \ge 5$), and all non-real one-reflection-class groups beyond $G(3,3,3)$ ($G(e,e,n)$ for $e, n \ge 3$ and non-real exceptional types). Since $\rho_3$ has nontrivial Galois conjugates~\cite[\S1.4]{Marin2020}, whether $\rho_3$ or a conjugate matches $R_m$, and whether $\rho_4$ is faithful, remain open.

\paragraph{Proof idea.}
(1)~We build a surjection $\varphi : \mathcal{B} \to B(3,3,3)$ from Corran and Picantin's four-generator presentation $P^\oplus(3,3,3)$~\cite[Theorem~2.1]{CP}.
(2)~Local monodromy around one mirror yields an orbit basis in which the relations force every entry, realizing $R_m \circ \varphi$ as an injective specialization ($m \notin \Q$) of a model $M : \mathcal{B} \to \GL_9(\Z[d, u^{\pm 1}])$.
(3)~In Bessis and Corran's dual Garside structure~\cite[Theorem~5.2, Corollary~8.2]{BC}, every element factors as a central power times a left-weighted word in $16$ simple elements; rescaling and conjugating $M$ forces any nontrivial kernel word to give a zero product of $u = 0$ matrices.
(4)~A positivity invariant in $\Z[[q]]^4$ ($q = -du$) shows that this $u = 0$ product preserves positive leading terms and cannot vanish.
Because the proof is checked in Lean~4, Section~\ref{sec:verification} gives the statement match; full proofs, matrices, and tables appear in Appendices~\ref{app:proofs}--\ref{app:details}.

\section{Formal verification}\label{sec:verification}

Theorem~\ref{thm:main} is proved in Lean~4~\cite{Lean} with Mathlib~\cite{Mathlib} as
\par\smallskip\noindent{\small\ttfamily
\hspace*{1em}theorem Marin.Paths.faithful333 \{m : $\C$\} (hm : $\forall$ z : $\Q$, m $\neq$ z) :\\
\hspace*{2.5em}Function.Injective (fun x : B cubic =>\\
\hspace*{4em}series.mapMatrix (transport (canonical (independent cubic m)) x))
}\par\smallskip\noindent
composing \texttt{bmr\_exists} (Lemma~\ref{lem:surjection}) with \texttt{via\_independent} (Lemmas~\ref{lem:flat}, \ref{lem:gauge}, \ref{lem:normal}--\ref{lem:positivity}, Propositions~\ref{prop:rigidity}, \ref{prop:faithfulM}):
\par\smallskip{\centering\small
\begin{tabular}{@{}ll@{}}
\toprule
Lean identifier & Mathematical object \\
\midrule
\texttt{cubic}, \texttt{X}, \texttt{Y cubic}, \texttt{B cubic} & $\omega$, $X \subset \C^3$, quotient by $4$ reflections (App.~\ref{app:proofs}), $\pi_1(X/W, [(0,1,3)])$ \\
\texttt{residues m}, \texttt{form p} & Residues $t_s$ of~\eqref{eq:residues}, mirror forms $b_p$, factor $1/(i\pi)$ in $dF = h\Omega F$ \\
\texttt{independent cubic m} & Proof of \texttt{Independent cubic m}: homotopy-invariant Picard transport \\
\texttt{canonical}, \texttt{transport} & Flat transport $\tau$, $R_m([\gamma]) = \Pi(w)^{-1}\tau(\gamma) \in \GL_9(\C[[h]])$ (Lemma~\ref{lem:flat}) \\
\texttt{series.mapMatrix}, \texttt{hm} & Scalar extension $\C[[h]] \hookrightarrow \C((h))$ and $m \in \C \setminus \Q$ \\
\bottomrule
\end{tabular}\par}\smallskip\noindent
Since \texttt{transport} maps into $\GL_9(\C[[h]])$ and \texttt{series.mapMatrix} extends scalars to $\GL_9(\C((h)))$, injectivity is faithfulness of $R_m$. The Lean proof formalizes all of Lemma~\ref{lem:surjection} (including Appendix~\ref{app:details}); the human check is that the tabulated definitions match $B(3,3,3)$ and $R_m$. Outside Lean, a finite check confirms the four involutions in \texttt{Y cubic} generate $G(3,3,3)$ ($54$ elements, one reflection class; Appendix~\ref{app:proofs}), while Marin's paper gives the field $\C((h))$ and Corollary~\ref{cor:group} via Theorem~7.1 (outside Lean). Only Lean's three standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}) are used, rechecked by the Nanoda kernel checker~\cite{Nanoda}. Zenodo archive: concept \href{https://doi.org/10.5281/zenodo.25299521}{10.5281/zenodo.25299521}, v1 \href{https://doi.org/10.5281/zenodo.25299522}{10.5281/zenodo.25299522}; replay in the \href{https://github.com/6/clank-lab/tree/marin-krammer-g333-v1/results/marin-krammer-g333}{formalization repository}.

\clearpage
\begin{appendices}

\section{Proof details (also checked in Lean)}\label{app:proofs}

Every lemma and proposition below is also formally proved in Lean~4 (Section~\ref{sec:verification}; module map in Appendix~\ref{app:tables}).

\subsection{Flat parallel transport and local gauge}\label{sec:monodromy}

Realize $W = G(3,3,3) \subset \GL_3(\C)$ as the group of $54$ monomial matrices whose nonzero entries are cube roots of unity with product~$1$. Fix $\omega = (-1 + i\sqrt{3})/2$, and index the nine reflections of $W$ by $p = (k,j) \in \F_3^2$ with linear forms
\[
  b_{0,j}(x) = x_2 - \omega^j x_1, \qquad
  b_{1,j}(x) = x_1 - \omega^j x_0, \qquad
  b_{2,j}(x) = x_2 - \omega^{-j} x_0.
\]
Then $X = \{x \in \C^3 : x_0^3, x_1^3, x_2^3 \text{ pairwise distinct}\}$, with basepoint $x_* = (0,1,3)$ and $B(3,3,3) = \pi_1(X/W, [x_*])$, composing paths right to left ($\gamma_2 \cdot \gamma_1$ runs $\gamma_1$ first). Conjugation by $s_p$ acts on $\F_3^2$ by $p * x = 2p - x$, so all nine reflections are conjugate and $\alpha(p,r) = 1$ for $p \neq r$ (with unique conjugator $y = -p-r$). In the mirror basis $\{e_p\}_{p \in \F_3^2}$, Marin's endomorphism $H_p = t_{s_p}$ acts by $H_p e_p = m e_p$ and $H_p e_x = e_{2p-x} - e_p$ ($x \neq p$), and $\Omega = \frac{1}{i\pi}\sum_{p \in \F_3^2} H_p\, db_p/b_p$.

\begin{lemma}[Flatness and path independence]\label{lem:flat}
For every $m \in \C$, the connection $\Omega$ satisfies $\Omega \wedge \Omega = 0$ on $X$. It determines a unique $W$-equivariant formal parallel transport $\tau(\gamma) \in \GL_9(\C[[h]])$ invariant under endpoint-fixing homotopies of continuous paths $\gamma : [0,1] \to X$ and agreeing with Picard iteration on $C^1$ arcs. Descending to $X/W$ defines a homomorphism $R_m : B(3,3,3) \to \GL_9(\C[[h]]) \subset \GL_9(\C((h)))$ with $R_m([\gamma]) = \Pi(w)^{-1}\tau(\gamma)$ for any lift $\gamma$ from $x_*$ to $w x_*$, where $\Pi(w) e_p = e_{wp}$.
\end{lemma}

\begin{proof}
The twelve codimension-$2$ flats of the mirror arrangement are the nine lines $\{x_2 = \omega^a x_1 = \omega^b x_0\}$ ($a, b \in \F_3$) and the three coordinate axes $\{x_i = x_j = 0\}$, each containing exactly three mirrors; under the indexing by $\F_3^2$, these are the twelve affine lines $\ell = \{p,p',p''\} \subset \F_3^2$, and every pair of distinct mirrors lies in a unique line $\ell$. Put $\Sigma_\ell = H_p + H_{p'} + H_{p''}$, and write $\mathbf{1}_C = \sum_{y \in C} e_y$ for a parallel coset $C$. For $x \in \ell$, $\Sigma_\ell e_x = m e_x$; for $x \in C \neq \ell$, $\Sigma_\ell e_x = \mathbf{1}_{C'} - \mathbf{1}_\ell$ where $C'$ is the third coset. Direct evaluation gives $H_p \mathbf{1}_{C'} = \mathbf{1}_C - 3e_p$ and $H_p \mathbf{1}_\ell = \mathbf{1}_\ell + (m-3)e_p$, so $[H_p, \Sigma_\ell] = 0$ and the three cyclic commutators on $\ell$ coincide. Hence $\Omega \wedge \Omega$ splits as a sum over the twelve lines $\ell$ of the common commutator times $\sum_{\mathrm{cyc}} d\log b_p \wedge d\log b_{p'}$; linear dependence of $b_p, b_{p'}, b_{p''}$ gives the Arnold identity $\sum_{\mathrm{cyc}} d\log b_p \wedge d\log b_{p'} = 0$, whence $\Omega \wedge \Omega = 0$.

Since $d\Omega = 0$ and $\Omega \wedge \Omega = 0$, standard local radial integration and gluing (formalized from scratch in Lean and detailed in Appendix~\ref{app:details}) yield a unique $W$-equivariant, homotopy-invariant formal parallel transport $\tau(\gamma) \in \GL_9(\C[[h]])$ agreeing with Picard iteration on $C^1$ arcs, descending to $R_m([\gamma]) = \Pi(w)^{-1}\tau(\gamma)$ on $B(3,3,3)$.
\end{proof}

Write $p_S = (0,0)$ for the mirror index of $b_S(x) = x_2 - x_1$, with reflection $s_S = s_{p_S}$, residue $H_S = H_{p_S}$, and permutation $J = \Pi(s_S)$. Along the holomorphic disk $\phi(z) = (0, 2-z, 2+z)$ ($|z| < 2$), the half-turn $\gamma_S(t) = \phi(e^{i\pi t})$ ($0 \le t \le 1$) projects to the braided reflection $\sigma_S \in B(3,3,3)$ (a generator of the monodromy around the mirror of $s_S$).

\begin{lemma}[Regular gauge and local conjugacy]\label{lem:gauge}
For every $m \in \C$, there exists $\Gamma_0 \in \GL_9(\C[[h]])$ with $\Gamma_0 \equiv I \pmod h$ such that
\[
  R_m(\sigma_S) = \Gamma_0 \bigl(J e^{h H_S}\bigr) \Gamma_0^{-1} \qquad \text{and} \qquad R_m(\sigma_S^2) \equiv I + 2h H_S \pmod{h^2}.
\]
\end{lemma}

\begin{proof}
On $|z| < 2$, $b_S(\phi(z)) = 2z$, while the other eight forms vanish only at $z^2 = -12$ or $|z| = 2$. Thus $\phi^*\Omega = \frac{1}{i\pi} K(z)\,\frac{dz}{z}$ with
\[
  K(z) = H_S + \sum_{p \neq p_S} \frac{z\,(b_p \circ \phi)'(z)}{b_p(\phi(z))} H_p
\]
holomorphic on $|z| < 2$, $K(0) = H_S$, and $J K(-z) = K(z) J$ (since $\phi(-z) = s_S \phi(z)$). Define holomorphic matrices $G_n(z)$ on $|z| < 2$ by $G_0(z) = I$ and
\[
  G_{n+1}(z) = \frac{1}{i\pi} \int_0^1 z\,\widetilde{N}_n(tz)\,dt, \qquad \widetilde{N}_n(z) = \frac{K(z) G_n(z) - G_n(z) H_S}{z},
\]
whose pole at $z = 0$ is removable because $G_0(0) = I$ and $G_n(0) = 0$ ($n \ge 1$). Along $\gamma_S(t) = \phi(e^{i\pi t})$, averaging $\Gamma_n(t) = \tfrac{1}{2}(G_n(e^{i\pi t}) + J G_n(-e^{i\pi t}) J)$ yields $\Gamma(t) = \sum_{n \ge 0} h^n \Gamma_n(t)$ with $\Gamma(0) \equiv I \pmod h$, $J \Gamma(1) = \Gamma(0) J$, and $\Gamma'(t) = h A(t) \Gamma(t) - \Gamma(t) h H_S$, where $A(t) = K(e^{i\pi t})$. Let $\Phi(t)$ solve $Y' = h A Y$ along $\gamma_S$ with $\Phi(0) = I$. Both $\Phi(t)\Gamma(0)$ and $\Gamma(t) e^{t h H_S}$ solve $Y' = h A Y$ with initial value $\Gamma_0 = \Gamma(0)$, so $\Phi(1)\Gamma_0 = \Gamma(1) e^{h H_S}$; multiplying on the left by $J = J^{-1}$ gives $R_m(\sigma_S) = J \Phi(1) = \Gamma_0(J e^{h H_S}) \Gamma_0^{-1}$. Integrating the degree-one Picard term around $z = e^{2\pi i t}$ gives $R_m(\sigma_S^2) \equiv I + 2h H_S \pmod{h^2}$.
\end{proof}

\subsection{Surjection from \texorpdfstring{$P^\oplus(3,3,3)$}{P+(3,3,3)} and orbit-basis rigidity}

Let $\mathcal{B}$ be the group with generators $S, T_0, T_1, T_2$ and defining relations
\begin{equation}\label{eq:cp}
  S T_i S = T_i S T_i \quad (i \in \Z/3\Z), \qquad T_1 T_0 = T_2 T_1 = T_0 T_2.
\end{equation}
Although Corran and Picantin proved $\mathcal{B} \cong B(3,3,3)$, our proof needs only a surjection $\varphi : \mathcal{B} \to B(3,3,3)$ sending $S$ to the specific braided reflection $\sigma_S$ of Lemma~\ref{lem:gauge}: if $R_m(\varphi(g)) = I$, faithfulness of the model $M$ (Proposition~\ref{prop:faithfulM} below) forces $g = 1$ and hence $\varphi(g) = 1$, keeping the proof self-contained from $\pi_1(X/W)$.

\begin{lemma}\label{lem:surjection}
There exists a surjective homomorphism $\varphi : \mathcal{B} \to B(3,3,3)$ such that $\varphi(S) = \sigma_S$.
\end{lemma}

\begin{proof}
Let $X^\sharp = \{x \in X : x_0 x_1 x_2 \neq 0\}$ and $Z = X^\sharp / W$, based at $y_* = [(-1,-4,-6)]$, and let $B_4 = \pi_1(\UConf_4(\C), \{0,1,64,216\})$ with standard positive Artin generators $\xi_1, \xi_2, \xi_3$. The map $[z_0,z_1,z_2] \mapsto \{0, -z_0^3, -z_1^3, -z_2^3\}$ induces $\iota : \pi_1(Z, y_*) \to B_4$, and $Z \hookrightarrow X/W$ induces $\psi : \pi_1(Z, y_*) \to \pi_1(X/W, [y_*])$.

Over $\{w_i\} \subset \C^*$, an orbit $[z] \in Z$ with $\{-z_i^3\} = \{w_i\}$ is uniquely determined by the cube root $z_0 z_1 z_2$ of $-\prod w_i$, so $Z \to \UConf_3(\C^*)$ is a connected regular $3$-sheeted cover. Adding the point $0$ identifies $\UConf_3(\C^*)$ up to homotopy with the $4$-sheeted cover $\UConf_{1,3}(\C) \cong \C \times \UConf_3(\C^*)$ of $\UConf_4(\C)$ whose fundamental group is the index-$4$ stabilizer $H_0$ of the strand at~$0$; lifting homotopies therefore shows that $\iota$ is injective with image in $H_0$. Put $\theta_1 = \xi_1^2$, $\theta_2 = \xi_2$, $\theta_3 = \xi_3$, so $\theta_1\theta_2\theta_1\theta_2 = \theta_2\theta_1\theta_2\theta_1$, $\theta_1\theta_3 = \theta_3\theta_1$, and $\theta_3\theta_2\theta_3 = \theta_2\theta_3\theta_2$; Reidemeister--Schreier with transversal $1, \xi_1, \theta_2\xi_1, \theta_3\theta_2\xi_1$ yields $H_0 = \langle \theta_1, \theta_2, \theta_3 \rangle$. Traversing $\theta_1$ rotates $z_0 z_1 z_2$ by a primitive cube root of unity while $\theta_2, \theta_3$ fix it, so $\mathrm{im}(\iota)$ is the index-$3$ kernel of the winding-mod-$3$ homomorphism $H_0 \to \Z/3\Z$, with $\theta_1^3$ lifted by $(-e^{2\pi i t}, -4, -6)$ and $\theta_2, \theta_3, \theta_1\theta_2\theta_1^{-1}$ lifting into $Z$. A second Reidemeister--Schreier step with transversal $1, \theta_1, \theta_1^2$ generates $\mathrm{im}(\iota)$ by $\theta_1^3, \theta_2, \theta_1\theta_2\theta_1^{-1}, \theta_1^2\theta_2\theta_1^{-2}, \theta_3$. Setting $\nu_0 = \theta_1\theta_2\theta_1^{-1}$ and $\nu_1 = \theta_1^2\theta_2\theta_1^{-2}$, the relation $\theta_1\theta_2\theta_1\theta_2 = \theta_2\theta_1\theta_2\theta_1$ gives
\[
  \nu_0^{-1} \theta_2 \nu_0 = \theta_1 \theta_2^{-1} \theta_1^{-1}(\theta_2\theta_1\theta_2\theta_1)\theta_1^{-2} = \theta_1 \theta_2^{-1} \theta_1^{-1}(\theta_1\theta_2\theta_1\theta_2)\theta_1^{-2} = \theta_1^2 \theta_2 \theta_1^{-2} = \nu_1,
\]
removing $\nu_1$ and giving $\mathrm{im}(\iota) = \langle \theta_1^3, \nu_0, \theta_2, \theta_3 \rangle$.

Let $\gamma_0, \tilde{T}_0, \tilde{T}_1, \tilde{S} \in \pi_1(Z, y_*)$ be the unique $\iota$-preimages of $\theta_1^3, \nu_0, \theta_2, \theta_3$ respectively, and set $\tilde{T}_2 = \tilde{T}_1 \tilde{T}_0 \tilde{T}_1^{-1}$. The loop $\gamma_0$ bounds the disk $(-w, -4, -6)$ ($|w| \le 1$) in $X$, so $\psi(\gamma_0) = 1$, and $\psi$ is surjective by polynomial approximation and small perturbation avoiding the coordinate hyperplanes (Appendix~\ref{app:details}). In $\mathrm{im}(\iota)$, the identity $\theta_2 \nu_0 \theta_2^{-1} = \theta_1^{-1}(\theta_1\theta_2\theta_1\theta_2)\theta_1^{-1}\theta_2^{-1} = \theta_1^{-1} \theta_2 \theta_1 = (\theta_1^3)^{-1} \nu_1 \theta_1^3$ together with $\psi(\gamma_0) = 1$ gives $\psi(\tilde{T}_2) = \psi(\iota^{-1}(\nu_1))$, whence $\psi(\tilde{T}_2)\psi(\tilde{T}_1) = \psi(\tilde{T}_1)\psi(\tilde{T}_0)$; likewise $\nu_0 \nu_1 = \nu_0(\nu_0^{-1}\theta_2 \nu_0) = \theta_2 \nu_0$ gives $\psi(\tilde{T}_0)\psi(\tilde{T}_2) = \psi(\tilde{T}_1)\psi(\tilde{T}_0)$, establishing $T_1 T_0 = T_2 T_1 = T_0 T_2$ under $\psi$. Likewise, conjugating $\theta_3\theta_2\theta_3 = \theta_2\theta_3\theta_2$ by $\theta_1$ and $\theta_1^2$ (using $\theta_1\theta_3 = \theta_3\theta_1$) gives $\theta_3\nu_0\theta_3 = \nu_0\theta_3\nu_0$ and $\theta_3\nu_1\theta_3 = \nu_1\theta_3\nu_1$, verifying~\eqref{eq:cp} on $(\psi(\tilde{S}), \psi(\tilde{T}_0), \psi(\tilde{T}_1), \psi(\tilde{T}_2))$ and yielding $\mathcal{B} \twoheadrightarrow \pi_1(X/W, [y_*])$. An explicit relative homotopy identifies the half-turn around $x_2 = x_1$ at $y_*$ with $\tilde{S}$, and a basepoint slide in $X$ to $[x_*]$ sends $\psi(\tilde{S})$ to $\sigma_S$ (Appendix~\ref{app:details}).
\end{proof}

Set $d = e^h - e^{-h}$, $u = e^{-mh/3}$, and $\lambda = u^{-3} = e^{mh}$ in $\C[[h]]$. Let $M : \mathcal{B} \to \GL_9(\Z[d, u, u^{-1}])$ be the explicit representation specified in Appendix~\ref{app:model}.

\begin{proposition}[Orbit-basis rigidity]\label{prop:rigidity}
For every $m \in \C \setminus \Q$, the pullback $R_m \circ \varphi : \mathcal{B} \to \GL_9(\C((h)))$ is conjugate over $\C[[h]]$ to the specialization of $M$ at $(d, u) = (e^h - e^{-h}, e^{-mh/3})$, and the specialization map $\Z[d, u, u^{-1}] \to \C((h))$ is injective.
\end{proposition}

\begin{proof}
Write $R = R_m \circ \varphi$. Since $\varphi(S) = \sigma_S$, $R(S) \equiv \Pi(s_{(0,0)}) \pmod h$. By~\eqref{eq:cp}, each $R(T_i) \pmod h$ is a conjugate $\Pi(s_{r_i})$ with $r_2 = 2r_1 - r_0$, and surjectivity of $\varphi$ forces $\{r_0, r_1\}$ to be a basis of $\F_3^2$. Conjugating by the permutation matrix of $(a_1, a_2) \mapsto a_1 r_0 + a_2(r_1 - r_0)$ fixes $e_{p_S}$ and aligns $R(T_i) \equiv \Pi(s_{(1,i)}) \pmod h$.

Since $m \notin \Q$, in particular $m \neq \pm 1$, so $H_S$ has eigenvalues $m, 1, -1$ with multiplicities $1, 4, 4$, with $J = +1$ on the $m$- and $1$-eigenspaces and $J = -1$ on the $(-1)$-eigenspace. By Lemma~\ref{lem:gauge}, $R(S)$ is semisimple with eigenvalues $\lambda, e^h, -e^{-h}$ of multiplicities $1, 4, 4$, $\det R(S) = \lambda$, and $R(S)^2 - d R(S) - I$ has rank-one image equal to the $\lambda$-eigenspace. Since $R(S)^2 \equiv I + 2h H_S \pmod{h^2}$, the vector $v = h^{-1}(R(S)^2 - d R(S) - I) e_{p_S} \in \C[[h]]^9$ satisfies $R(S) v = \lambda v$ and $v \equiv (2m-2)e_{p_S} \pmod h$. Put $\Delta_0 = T_1 T_0$ and form the nine orbit vectors
\[
  v, \qquad \eta_i = R(T_i) v, \qquad \zeta_i = R(S) \eta_i \quad (i \in \Z/3\Z), \qquad \kappa_+ = R(\Delta_0) v, \qquad \kappa_- = R(\Delta_0)^{-1} v,
\]
which reduce modulo $h$ to $(2m-2)$ times the nine distinct standard basis vectors and thus form a $\C[[h]]$-basis.

In $\mathcal{B}$, $\Delta = \Delta_0 S \Delta_0 S$ satisfies $S\Delta_0 S T_{i-1} = T_i S\Delta_0 S$ and $\Delta_0 T_i = T_{i+2} \Delta_0$, so $\Delta$ is central. Hence $R(\Delta)$ commutes with $R(S)$, preserves the one-dimensional $\lambda$-eigenspace $\C((h))v$, and therefore acts by the same scalar $\mu \in \C[[h]]$ on every orbit vector. Modulo $h$, $\Delta$ maps to a central element of $W$, which acts trivially by conjugation on reflections, so $R(\Delta) \equiv I \pmod h$ and $\mu \equiv 1 \pmod h$. Since $\mu^9 = \det R(\Delta) = \lambda^6 = u^{-18}$, we get $(\mu u^2)^9 = 1$ and hence $\mu = u^{-2}$, giving $R(S)\kappa_+ = u\kappa_-$.

From~\eqref{eq:cp} and the rank-one image of $g^2 - dg - I$ ($g \in \{R(S), R(T_i)\}$), every remaining column of $R(S)$ and $R(T_i)$ is uniquely forced: braiding gives $R(T_i)\zeta_i = \lambda\zeta_i$ and $R(T_i S)\zeta_i \in \C((h))v$, fixing $R(S)\zeta_i = \eta_i + d\zeta_i - dv$ and $R(T_i)\eta_i = v + d\eta_i - d\lambda\zeta_i$; the remaining columns $R(T_i)\kappa_-$, $R(T_i)\zeta_{i\pm 1}$, $R(T_i)\kappa_+$, $R(T_i)\eta_{i+1}$, and the coefficient $\beta$ in $R(S)\kappa_-$ are derived step by step in Appendix~\ref{app:details} (and certified in Lean; Section~\ref{sec:verification}), matching Appendix~\ref{app:model}.

Finally, for $m \in \C \setminus \Q$, distinct pairs $(a,b) \in \Z^2$ yield distinct frequencies $a - bm/3$. Evaluating derivatives at $h = 0$ of any vanishing finite $\Q$-linear combination of $e^{(a-bm/3)h}$ yields a nonsingular Vandermonde system, so $\Z[e^{\pm h}, u^{\pm 1}] \hookrightarrow \C((h))$ is injective; since $d = E - E^{-1}$ and $U$ are algebraically independent in the Laurent ring $\Z[E^{\pm 1}, U^{\pm 1}]$, the specialization $\Z[d, u, u^{-1}] \hookrightarrow \C((h))$ is injective.
\end{proof}

\subsection{Dual Garside normal form and specialization at \texorpdfstring{$u = 0$}{u = 0}}\label{sec:separation}

Set $\delta = \Delta_0 S = T_1 T_0 S \in \mathcal{B}$ (so $\delta^2 = \Delta$). Bessis and Corran (Theorem~5.2 and Corollary~8.2 of their paper) show that $B(3,3,3)$ admits a dual Garside structure whose $18$ simple elements---counted by the Catalan number $\mathrm{Cat}(G(3,3,3)) = 18$---consist of $1$, $\delta$, eight degree-$1$ \emph{atoms} $a_0, \dots, a_7$ (with $a_0 = S$, $a_1 = T_0$, $a_2 = T_1$, $a_3 = T_2$), and eight degree-$2$ simple elements $c_i = \delta a_i^{-1}$ listed in Appendix~\ref{app:tables}. We call the $16$ simple elements other than $1$ and $\delta$ the \emph{proper simple elements}. Our proof below uses only the combinatorial version built from the $24$ triple identities $a_i a_j a_k = \delta$ and the conjugation action $\rho(x) = \delta^{-1} x \delta$, which acts on atom indices by $(0\,7)(1\,5)(2\,6)(3\,4)$ and preserves the triples via $(i,j,k) \mapsto (j, k, \rho(i))$; all follow directly from~\eqref{eq:cp} in $\mathcal{B}$ (Appendix~\ref{app:tables}).

Using the triple table in Appendix~\ref{app:tables}, define the \emph{left atomic divisors} of an atom $x$ to be $\{x\}$ and those of $c_z$ to be the first entries $x$ of triples $(x,y,z)$. A pair $(f_1, f_2)$ of proper simple elements is \emph{left-weighted} if neither of the following holds:
\begin{itemize}\setlength{\itemsep}{1pt}
  \item $f_1 = c_z$ and $z$ is a left atomic divisor of $f_2$;
  \item $f_1 = x$ is an atom and some left atomic divisor $y$ of $f_2$ appears in a triple $(x,y,z)$.
\end{itemize}
(In Bessis and Corran's dual Garside structure, this agrees with the condition that $f_1$ is the greatest simple left divisor of $f_1 f_2$, a fact not used below.) A word $g_1 \cdots g_\ell$ in the $16$ proper simple elements is \emph{left-weighted} if every adjacent pair $(g_r, g_{r+1})$ is left-weighted.

\begin{lemma}[Normal form with respect to $\delta$]\label{lem:normal}
Every element of $\mathcal{B}$ can be written as $\delta^j g_1 \cdots g_\ell$ with $j \in \Z$ and $g_1 \cdots g_\ell$ a left-weighted word in the $16$ proper simple elements.
\end{lemma}

\begin{proof}
Each positive generator is an atom, and each inverse satisfies $x^{-1} = yz\delta^{-1}$ via a triple $(x,y,z)$. Pushing powers of $\delta$ left by $f \delta^{\pm 1} = \delta^{\pm 1} \rho(f)$ yields $\delta^j g_1 \cdots g_\ell$. Replacing any non-left-weighted adjacent pair via $x \cdot y = c_z$, $x \cdot c_w = c_z \cdot y'$, $c_z \cdot z = \delta$, or $c_z \cdot c_w = \delta y'$ (pushing $\delta$ left) either decreases the total degree $\sum \deg(g_r)$ by $3$, or preserves it while strictly decreasing $\sum_{r=1}^{\ell-1} 2^{\sum_{k > r} \deg(g_k)}$, so the rewriting terminates.
\end{proof}

Substitute $d = -q/u$ over $\Q(d,u)$, where $q$ is a new indeterminate independent of $u$. Set $\widetilde{M}(f) = u^{4 - \deg f} M(f)$ for each proper simple element $f$ and $J_\delta = u M(\delta)$ (so $J_\delta^2 = u^2 M(\Delta) = I$), and let $L \in \GL_9(\Q(q,u))$ be the lower-triangular conjugation matrix in Appendix~\ref{app:model}. While Appendix~\ref{app:model} defines $M$ via its action on column vectors, throughout Lemma~\ref{lem:u0} and Proposition~\ref{prop:faithfulM} we let matrices act on row vectors on the right.

\begin{lemma}[Values at $u = 0$]\label{lem:u0}
All $16$ conjugated matrices $L^{-1} \widetilde{M}(f) L$ and $L^{-1} J_\delta L$ are polynomial in $u$. Writing $\overline{M}(f) \in M_9(\Q(q))$ for the value of $L^{-1} \widetilde{M}(f) L$ at $u = 0$, the following finite identities hold over $\Q(q)$:
\begin{enumerate}
  \item Every atom matrix $\overline{M}(a)$ has rank~$1$, and every degree-$2$ simple matrix $\overline{M}(c)$ has rank~$4$, with $9 \times 4$ and $4 \times 9$ coordinate matrices $Q_c, E_c$ satisfying $E_c Q_c = I_4$ and $\overline{M}(c) Q_c E_c = \overline{M}(c)$.
  \item For every left-weighted atom-to-atom pair $(a, a')$, $\overline{M}(a)\overline{M}(a') \neq 0$.
  \item For every left-weighted atom-to-degree-$2$ pair $(a, c)$, the row space of $\overline{M}(a)\overline{M}(c) Q_c$ is spanned by $p_* = (q, q, q, 1 + 2q - q^2 + q^3)$.
  \item For every left-weighted degree-$2$-to-atom pair $(c, a)$, $E_c \overline{M}(a)$ has exactly one nonzero row.
  \item For every left-weighted pair $(c, c')$ of degree-$2$ simple elements, the map $w \mapsto w E_c \overline{M}(c') Q_{c'}$ equals $s\,(\pi_2 \circ \Theta \circ \pi_1)$, where $s \in \Q(q)^\times$ is a nonzero scalar, $\pi_1, \pi_2$ are cyclic permutations of the first three coordinates, and $\Theta \in \{I, \Theta_1, \Theta_2\}$, with
  \begin{align*}
    \Theta_1(x,y,z,t) &= \bigl(x,\; y,\; z,\; (1-q)(x+y+z) + q^2 t\bigr), \\
    \Theta_2(x,y,z,t) &= \bigl(qt,\; qz,\; x,\; (1-q+q^2)x - qy + z + qt\bigr).
  \end{align*}
\end{enumerate}
\end{lemma}

\begin{proof}
The explicit coordinate matrices $Q_{c_i}$ and $E_{c_i}$ are printed in Appendix~\ref{app:tables} (together with the transition types of all $40$ left-weighted degree-$2$ pairs and the worked example $(c_0, c_3)$ giving $-\Theta_2$), and polynomiality in $u$ together with the finite rational-function identities~(1)--(5) follow by direct matrix arithmetic from Appendix~\ref{app:model} and are verified in Lean (Section~\ref{sec:verification}).
\end{proof}

\subsection{Positivity induction, faithfulness of \texorpdfstring{$M$}{M}, and proof of Theorem~\ref{thm:main}}

For $f = \sum_{r \ge 0} f_r q^r \in \Z[[q]]$, let $\mathrm{ord}_q(f) = \min\{r : f_r \neq 0\}$ ($\mathrm{ord}_q(0) = \infty$), and call $f$ \emph{positive} if $f \neq 0$ and $f_{\mathrm{ord}_q(f)} > 0$. For a nonzero tuple $(x,y,z,t) \in \Z[[q]]^4$, its \emph{normalization} divides all four entries by $q^{n_0}$, where $n_0 = \min\{\mathrm{ord}_q(x), \mathrm{ord}_q(y), \mathrm{ord}_q(z), \mathrm{ord}_q(t)\}$, so that at least one constant term is nonzero.

While $\Theta_1$ directly preserves positivity, $\Theta_2$ subtracts $qy$ in the fourth coordinate and shifts valuations, so leading terms can cancel when $x_0 = z_0 = 0$ and $y_0 > 0$. The invariant below controls the higher-order coefficients of the differences $a = y - qx$ and $b = t - x$, indexed by the parity of $\mathrm{ord}_q(z)$, so that every cancellation leaves a positive next coefficient.

\begin{lemma}[Positivity invariant]\label{lem:positivity}
Starting from $p_* = (q, q, q, 1+2q-q^2+q^3)$, after any finite sequence of cyclic permutations of the first three coordinates and applications of $\Theta_1$ and $\Theta_2$, all four entries are positive power series in $\Z[[q]]$.
\end{lemma}

\begin{proof}
Normalizing after each step commutes with linearity and preserves positivity. We show by induction that the normalized tuple $(x,y,z,t) \in \Z[[q]]^4$ has four positive entries and satisfies:
\begin{enumerate}
  \item $t_0 > 0$ and $t_0 \ge x_0 + y_0 + z_0$; if $x_0 = y_0 = z_0 = 0$, then $x_1, y_1, z_1 \ge t_0$.
  \item For every cyclic permutation of $(x,y,z)$ with $x_0 > 0$ and $y_0 = 0$, $y_1 \ge x_0$.
  \item For every cyclic permutation of $(x,y,z)$ with $x_0 > 0$ and $y_0 = z_0 = 0$, setting $n = \mathrm{ord}_q(z) \ge 1$, $a = y - qx$, and $b = t - x$: if $n = 2k$, then $\mathrm{ord}_q(a), \mathrm{ord}_q(b) \ge k$ and $a_k \ge 0$; if $n = 2k+1$, then $\mathrm{ord}_q(a) \ge k+1$, $\mathrm{ord}_q(b) \ge k$, and $b_k \ge 0$; when $n = 1$, also $a_1 \ge b_0$.
\end{enumerate}

The seed $p_*$ satisfies~(1)--(3) (with $x_0 = y_0 = z_0 = 0$, $t_0 = 1$, $x_1 = y_1 = z_1 = 1$), and all three conditions are cyclically invariant. For $\Theta_1(x,y,z,t) = (x, y, z, t')$: if $x_0 = y_0 = z_0 = 0$, normalizing by $q$ yields three positive constants $x_1, y_1, z_1$ and fourth constant $x_1 + y_1 + z_1 > 0$. Otherwise $t'_0 = x_0 + y_0 + z_0 > 0$; when $x_0 > 0$ and $y_0 = z_0 = 0$, $a$ is unchanged and $b' = (1-q)(a+z) + q^2 b$ preserves~(3), with $b'_k = 0$ for $n = 2k+1$ and $a_1 \ge b_0 \ge 0 = b'_0$ at $n = 1$. For $\Theta_2$, the first three entries stay positive and~(1)--(3) hold in all four cases determined by which of $x_0, y_0, z_0$ are positive; the case-by-case check is given in Appendix~\ref{app:details} and verified in Lean.
\end{proof}

\begin{proposition}[Faithfulness of $M$]\label{prop:faithfulM}
The explicit representation $M : \mathcal{B} \to \GL_9(\Z[d, u, u^{-1}])$ of Appendix~\ref{app:model} is faithful.
\end{proposition}

\begin{proof}
Suppose $g \in \mathcal{B}$ satisfies $M(g) = I$. By Lemma~\ref{lem:normal}, write $g = \delta^j g_1 \cdots g_\ell$ for $j \in \Z$ and a left-weighted word $g_1 \cdots g_\ell$ in the $16$ proper simple elements, of total degree $N = \sum_{r=1}^\ell \deg(g_r)$. Substituting $d = -q/u$ gives $M(\delta^j g_1 \cdots g_\ell) = I$ in $\GL_9(\Q(q,u))$.

Since $\det M(f) = u^{-3\deg f}$ and $\det M(\delta) = u^{-9}$, taking determinants gives $3j + N = 0$. Multiplying $\widetilde{M}(f) = u^{4-\deg f} M(f)$ along $g_1 \cdots g_\ell$ yields
\[
  \prod_{r=1}^\ell \widetilde{M}(g_r) = u^{4\ell - N} M(\delta)^{-j} = u^{4\ell - N + j} J_\delta^{-j}.
\]
If $\ell > 0$, then $N \le 2\ell$ implies $4\ell - N + j = 4(\ell - N/3) \ge \frac{4}{3}\ell > 0$. Conjugating by $L$ and evaluating at $u = 0$ annihilates the right-hand side (as $L^{-1} J_\delta L$ is a polynomial involution in $u$ by Lemma~\ref{lem:u0}), forcing $\prod_{r=1}^\ell \overline{M}(g_r) = 0$.

On the other hand, choose an initial row vector $w_0 \in \Q(q)^9$ as follows. If $g_1$ is an atom, pick $w_0$ with $w_0 \overline{M}(g_1) \neq 0$ (Lemma~\ref{lem:u0}(1)). If $\deg(g_1) = 2$, say $g_1 = c_i$, then $(a_i, c_i)$ is left-weighted (from Appendix~\ref{app:tables}, no left atomic divisor of $c_i$ appears second in a triple starting with $a_i$); choose $w_0$ to be a nonzero row of $\overline{M}(a_i)$, so $(w_0 \overline{M}(g_1)) Q_{g_1} \in \Q(q)^\times p_*$ by Lemma~\ref{lem:u0}(3). Walking along $g_1, \dots, g_\ell$: atom-to-atom steps stay nonzero in the rank-$1$ row space (Lemma~\ref{lem:u0}(1)--(2)); atom-to-degree-$2$ steps reset the coordinate vector to a nonzero multiple of $p_*$ (Lemma~\ref{lem:u0}(3)); degree-$2$-to-degree-$2$ steps apply a nonzero scalar multiple of a cyclic permutation and one of $I, \Theta_1, \Theta_2$ (Lemma~\ref{lem:u0}(1), (5)); and degree-$2$-to-atom steps read off a single coordinate into the atom's rank-$1$ row space (Lemma~\ref{lem:u0}(4)). By Lemma~\ref{lem:positivity}, no coordinate vanishes, so $w_0 \prod_{r=1}^\ell \overline{M}(g_r) \neq 0$ by Lemma~\ref{lem:u0}(1), a contradiction. Thus $\ell = 0$, hence $N = j = 0$ and $g = 1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $m \in \C \setminus \Q$ and suppose $w \in B(3,3,3)$ satisfies $R_m(w) = I$. By Lemma~\ref{lem:surjection}, write $w = \varphi(g)$ with $g \in \mathcal{B}$. By Proposition~\ref{prop:rigidity}, $R_m \circ \varphi$ is conjugate to an injective specialization of $M$, so $M(g) = I$. Proposition~\ref{prop:faithfulM} gives $g = 1$, whence $w = \varphi(1) = 1$.
\end{proof}

As a by-product, the same argument shows that $\varphi : \mathcal{B} \to B(3,3,3)$ is injective as well as surjective, recovering Corran and Picantin's presentation theorem for $B(3,3,3)$.

\section{Explicit orbit matrices and conjugation basis}\label{app:model}

In the ordered orbit basis $(v, \eta_0, \eta_1, \eta_2, \zeta_0, \zeta_1, \zeta_2, \kappa_+, \kappa_-)$, with $\lambda = u^{-3}$ and $\beta = \bigl(d^2(1-u^2) - du\bigr)/u^3$, the representation $M : \mathcal{B} \to \GL_9(\Z[d, u, u^{-1}])$ acts on column vectors by
\begin{align*}
  S v &= \lambda v, & S \eta_i &= \zeta_i, & S \zeta_i &= \eta_i + d \zeta_i - d v, \\
  S \kappa_+ &= u \kappa_-, & S \kappa_- &= u^{-1} \kappa_+ + d \kappa_- + \beta v,
\end{align*}
and, for each $i \in \Z/3\Z$ with $j = i - 1$ and $k = i + 1$ modulo~$3$, setting $Y_i = \eta_k - dv + d \zeta_k$,
\begin{align*}
  T_i v &= \eta_i, & T_i \eta_i &= v + d \eta_i - d\lambda \zeta_i, & T_i \eta_j &= \kappa_+, \\
  T_i \zeta_i &= \lambda \zeta_i, & T_i \zeta_j &= u \zeta_k, & T_i \zeta_k &= u^{-1} \zeta_j + d \zeta_k - du^{-2} \zeta_i, \\
  T_i \kappa_+ &= \eta_j + d \kappa_+ - du\lambda \zeta_i, & T_i \kappa_- &= Y_i, & T_i \eta_k &= \kappa_- + d Y_i - du^{-1} \zeta_i + d \eta_i - d T_i \zeta_k.
\end{align*}
The lower-triangular conjugation matrix $L \in \GL_9(\Q(q, u))$ of Appendix~\ref{sec:separation} has diagonal
\[
  (u^{-4},\; u^{-3},\; u^{-3},\; u^{-3},\; u^{-4},\; u^{-4},\; u^{-4},\; u^{-4},\; 1)
\]
and nonzero strictly lower-triangular entries (zero-based indices $0, \dots, 8$)
\begin{align*}
  L_{1,0} = L_{2,0} = L_{3,0} &= q^{-1} u^{-3}, & L_{4,0} = L_{5,0} = L_{6,0} &= -q^{-1} u^{-4}, & L_{8,0} &= -q^{-2} u^{-2}, \\
  L_{4,1} = L_{5,1} = L_{6,1} &= -u^{-4}, & L_{5,4} = L_{6,4} = L_{6,5} &= u^{-4}.
\end{align*}

\section{Simple elements, twenty-four triples, and coordinate tables}\label{app:tables}

The eight atoms $a_0, \dots, a_7 \in \mathcal{B}$ are
\[
  a_0 = S,\quad a_1 = T_0,\quad a_2 = T_1,\quad a_3 = T_0^{-1}T_1T_0,\quad a_4 = S^{-1}T_0S,\quad a_5 = S^{-1}T_1S,
\]
\[
  a_6 = S^{-1}T_0^{-1}T_1T_0S,\qquad a_7 = S^{-1}T_0^{-1}ST_1S^{-1}T_0S,
\]
and the eight degree-$2$ simple elements are $c_i = \delta a_i^{-1}$ ($0 \le i \le 7$), where $\delta = T_1 T_0 S$. Note that $a_3 = T_2$ (since $T_1 T_0 = T_0 T_2$) and $a_6 = S^{-1} T_2 S$. Conjugation by $\delta$ acts on atom indices via $\rho = (0\,7)(1\,5)(2\,6)(3\,4)$ and sends $c_i$ to $c_{\rho(i)}$. The $24$ triples $(i,j,k)$ with $a_i a_j a_k = \delta$ are:
\begin{center}
\begin{tabular}{@{}cccccccc@{}}
\toprule
$(0,4,6)$ & $(0,5,4)$ & $(0,6,5)$ & $(1,0,6)$ & $(1,3,0)$ & $(1,6,3)$ & $(2,0,4)$ & $(2,1,0)$ \\
$(2,4,1)$ & $(3,0,5)$ & $(3,2,0)$ & $(3,5,2)$ & $(4,1,6)$ & $(4,6,7)$ & $(4,7,1)$ & $(5,2,4)$ \\
$(5,4,7)$ & $(5,7,2)$ & $(6,3,5)$ & $(6,5,7)$ & $(6,7,3)$ & $(7,1,3)$ & $(7,2,1)$ & $(7,3,2)$ \\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Derivation in $\mathcal{B}$.}
From~\eqref{eq:cp}, $\Delta_0 = T_1 T_0 = T_2 T_1 = T_0 T_2$ satisfies $\Delta_0 T_i = T_{i-1} \Delta_0$, hence $\delta^{-1} T_i \delta = S^{-1} \Delta_0^{-1} T_i \Delta_0 S = S^{-1} T_{i+1} S$; this gives $\rho(1) = 5$, $\rho(2) = 6$, and $\rho(3) = 4$. Moreover, $T_1^{-1} S T_1 = S T_1 S^{-1}$ yields $\delta^{-1} S \delta = S^{-1} T_0^{-1} (S T_1 S^{-1}) T_0 S = a_7$, so $\rho(0) = 7$. Since $\delta^2 = \Delta$ is central in $\mathcal{B}$, $\rho$ is an involution, fixing the remaining values $\rho(5) = 1$, $\rho(6) = 2$, $\rho(4) = 3$, and $\rho(7) = 0$.

Whenever $a_i a_j a_k = \delta$, multiplying on the left by $a_i^{-1}$ and on the right by $\delta^{-1} a_i \delta = a_{\rho(i)}$ yields $a_j a_k a_{\rho(i)} = \delta$. Thus the set of triples is closed under $(i,j,k) \mapsto (j, k, \rho(i))$. The $24$ listed triples partition into four orbits of length~$6$ under this map, generated by $(2,1,0)$, $(3,2,0)$, $(1,3,0)$, and $(2,4,1)$. The first three hold by $T_1 T_0 S = T_2 T_1 S = T_0 T_2 S = \delta$, and the fourth holds by $a_2 a_4 a_1 = T_1 (S^{-1} T_0 S) T_0 = T_1 (T_0 S T_0^{-1}) T_0 = T_1 T_0 S = \delta$.

\paragraph{Explicit coordinate matrices $Q_{c_i}$ and $E_{c_i}$.}
Using zero-based row and column indices, the nonzero entries $(r,c)\colon \text{entry}$ of the $9 \times 4$ matrices $Q_{c_i}$ of Lemma~\ref{lem:u0} are:
\begin{flushleft}\small
$Q_{c_0}$: $(4,0)\colon q$, $(5,0)\colon -q$, $(5,1)\colon q$, $(6,1)\colon -q$, $(6,2)\colon q$, $(7,3)\colon 1$.\\
$Q_{c_1}$: $(2,3)\colon -1$, $(3,2)\colon -1$, $(5,1)\colon -q$, $(6,1)\colon q$, $(8,0)\colon -q^{-2}$.\\
$Q_{c_2}$: $(1,2)\colon -1$, $(3,3)\colon -1$, $(4,1)\colon -1$, $(4,2)\colon -1$, $(5,1)\colon 1$, $(8,0)\colon -q^{-2}$.\\
$Q_{c_3}$: $(1,3)\colon -1$, $(2,2)\colon -1$, $(4,1)\colon -q$, $(4,3)\colon -1$, $(5,1)\colon q$, $(8,0)\colon -q^{-2}$.\\
$Q_{c_4}$: $(2,2)\colon 1$, $(5,1)\colon 1$, $(6,1)\colon -1$, $(6,3)\colon q^{-1}$, $(8,0)\colon q^{-2}$.\\
$Q_{c_5}$: $(1,2)\colon q^{-1}$, $(4,2)\colon q^{-1}$, $(4,3)\colon q^{-1}$, $(5,3)\colon -q^{-1}$, $(6,1)\colon 1$, $(8,0)\colon q^{-2}$.\\
$Q_{c_6}$: $(1,2)\colon 1$, $(4,1)\colon 1$, $(4,2)\colon 1$, $(5,1)\colon -1$, $(5,3)\colon q^{-1}$, $(6,3)\colon -q^{-1}$, $(8,0)\colon q^{-2}$.\\
$Q_{c_7}$: $(4,0)\colon 1$, $(5,0)\colon -1$, $(5,1)\colon 1$, $(6,1)\colon -1$, $(6,2)\colon 1$, $(8,3)\colon q^{-2}$.
\end{flushleft}
The nonzero entries $(r,c)\colon \text{entry}$ of the $4 \times 9$ matrices $E_{c_i}$ are:
\begin{flushleft}\small
$E_{c_0}$: $(0,0)\colon q^{-1}-q^{-2}$, $(0,1)\colon 1-q^{-1}$, $(0,4)\colon q^{-1}$, $(1,0)\colon q^{-1}-q^{-2}$, $(1,1)\colon -q^{-1}$, $(1,2)\colon 1$, $(1,4)\colon q^{-1}$, $(1,5)\colon q^{-1}$, $(2,0)\colon q^{-1}-q^{-2}$, $(2,1)\colon -q^{-1}$, $(2,3)\colon 1$, $(2,4)\colon q^{-1}$, $(2,5)\colon q^{-1}$, $(2,6)\colon q^{-1}$, $(3,7)\colon 1$.\\
$E_{c_1}$: $(0,1)\colon -q^{-1}$, $(0,8)\colon -q^2$, $(1,0)\colon q^{-2}$, $(1,1)\colon 1+q^{-1}$, $(1,4)\colon -1-q^{-1}$, $(1,5)\colon -1-q^{-1}$, $(1,6)\colon -1$, $(2,0)\colon -q^{-1}$, $(2,3)\colon -1$, $(2,7)\colon -q^{-1}$, $(3,2)\colon -1$.\\
$E_{c_2}$: $(0,2)\colon -q^{-1}$, $(0,8)\colon -q^2$, $(1,0)\colon q^{-2}$, $(1,1)\colon 1+q^{-1}$, $(1,4)\colon -1-q^{-1}$, $(1,5)\colon -q^{-1}$, $(1,6)\colon -q^{-1}$, $(2,0)\colon -q^{-1}$, $(2,1)\colon -1$, $(2,7)\colon -q^{-1}$, $(3,3)\colon -1$.\\
$E_{c_3}$: $(0,3)\colon -q^{-1}$, $(0,8)\colon -q^2$, $(1,0)\colon q^{-2}$, $(1,1)\colon 1+q^{-1}$, $(1,4)\colon -1-q^{-1}$, $(1,5)\colon -1$, $(2,0)\colon -q^{-1}$, $(2,2)\colon -1$, $(2,7)\colon -q^{-1}$, $(3,1)\colon -1$.\\
$E_{c_4}$: $(0,0)\colon -q^{-1}$, $(0,1)\colon -q$, $(0,4)\colon q$, $(0,8)\colon q^2$, $(1,0)\colon 1-q^{-1}$, $(1,1)\colon -1$, $(1,4)\colon 1$, $(1,5)\colon 1$, $(1,7)\colon q$, $(2,0)\colon 1$, $(2,2)\colon 1$, $(2,3)\colon q$, $(3,0)\colon -1$, $(3,1)\colon -q$, $(3,4)\colon q$, $(3,5)\colon q$, $(3,6)\colon q$.\\
$E_{c_5}$: $(0,0)\colon -q^{-1}$, $(0,1)\colon -q$, $(0,4)\colon q$, $(0,5)\colon q$, $(0,8)\colon q^2$, $(1,0)\colon 1-q^{-1}$, $(1,1)\colon -1$, $(1,4)\colon 1$, $(1,5)\colon 1$, $(1,6)\colon 1$, $(1,7)\colon q$, $(2,0)\colon 1$, $(2,1)\colon q$, $(2,3)\colon 1$, $(3,0)\colon -1$, $(3,1)\colon -q$, $(3,4)\colon q$.\\
$E_{c_6}$: $(0,0)\colon -q^{-1}$, $(0,1)\colon -q$, $(0,4)\colon q$, $(0,5)\colon q$, $(0,6)\colon q$, $(0,8)\colon q^2$, $(1,0)\colon 1-q^{-1}$, $(1,1)\colon -1$, $(1,4)\colon 1$, $(1,7)\colon q$, $(2,0)\colon 1$, $(2,1)\colon 1$, $(2,2)\colon q$, $(3,0)\colon -1$, $(3,1)\colon -q$, $(3,4)\colon q$, $(3,5)\colon q$.\\
$E_{c_7}$: $(0,1)\colon -1$, $(0,3)\colon q^{-1}$, $(0,4)\colon 1$, $(1,1)\colon q^{-1}-1$, $(1,4)\colon 1$, $(1,5)\colon 1$, $(2,1)\colon -1$, $(2,2)\colon q^{-1}$, $(2,4)\colon 1$, $(2,5)\colon 1$, $(2,6)\colon 1$, $(3,0)\colon -q^{-1}$, $(3,8)\colon q^2$.
\end{flushleft}
Among the $40$ left-weighted degree-$2$ pairs $(c_i, c_j)$, the $8$ diagonal pairs $(c_i, c_i)$ give $\Theta_1$ (with scalar $1$ and post-shift $(x,y,z)\mapsto(z,x,y)$), the $8$ conjugate pairs $(c_i, c_{\rho(i)})$ give $I$ (with scalars $q, -1$, or $-q^2$ and a cyclic shift), and the remaining $24$ pairs give $\Theta_2$ (with scalars $\pm q^k$ and cyclic shifts). For example, on the left-weighted pair $(c_0, c_3)$, direct evaluation from Appendix~\ref{app:model} gives
\[
  E_{c_0}\overline{M}(c_3)Q_{c_3} =
  \begin{pmatrix}
    0 & 0 & -1 & -1+q-q^2 \\
    0 & 0 & 0 & q \\
    0 & -q & 0 & -1 \\
    -q & 0 & 0 & -q
  \end{pmatrix},
\]
which acts on row vectors $(x,y,z,t)$ on the right as $-\Theta_2(x,y,z,t)$.

\paragraph{Lean certification map.}
In the Lean formalization:
\begin{itemize}\setlength{\itemsep}{2pt}
  \item Proposition~\ref{prop:rigidity} is certified by \texttt{orbit\_columns} in \texttt{OrbitColumns.lean} (using \texttt{Rigidity.lean}; applied in \texttt{Transfer.lean}).
  \item The triple and $\rho$ identities in $\mathcal{B}$ are proved by \texttt{local\_of\_presented} in \texttt{Lift.lean}.
  \item The matrices $E_{c_i}, Q_{c_i}$ of Lemma~\ref{lem:u0} are stored in \texttt{Tables.lean} as \texttt{E} and \texttt{P} evaluated at \texttt{(true, dualLabel i)}, where \texttt{dualLabel} fixes $0,\dots,6$ and maps $7$ to $8$.
  \item Lemma~\ref{lem:u0} is verified by \texttt{Words.j\_ok} and \texttt{Integral.good\_all} (polynomiality),\\ and by \texttt{Edges.leftInverse}, \texttt{Edges.initialOK}, and \texttt{Edges.legalOK} (identities~(1)--(5)).
\end{itemize}

\section{Routine derivations and case-check details}\label{app:details}

\subsection{Local integration and homotopy invariance for Lemma~\ref{lem:flat}}

On any open ball $U \subset X$ centered at $x_c$, define $C^1$ matrices $F_{U,n} : U \to M_9(\C)$ by $F_{U,0} = I$ and
\[
  F_{U,n+1}(x) = \int_0^1 \Omega_{x_c + t(x-x_c)}(x-x_c)\, F_{U,n}\bigl(x_c + t(x-x_c)\bigr)\, dt.
\]
By induction, $d\Omega = 0$, and $\Omega \wedge \Omega = 0$, each $1$-form $\Omega F_{U,n}$ is closed on $U$. Differentiating under the integral on compact sub-balls turns the directional derivative along $v$ into
\[
  \int_0^1 \frac{d}{dt}\Bigl(t\,\Omega_{x_c+t(x-x_c)}(v) F_{U,n}\bigl(x_c+t(x-x_c)\bigr)\Bigr)\,dt = \Omega_x(v) F_{U,n}(x).
\]
Thus $F_U = \sum_{n \ge 0} h^n F_{U,n} \in \GL_9(\C[[h]])$ solves $dF_U = h\Omega F_U$ on $U$.

On any convex overlap $U \cap U'$, ODE uniqueness along straight segments gives $F_U(y)F_U(x)^{-1} = F_{U'}(y)F_{U'}(x)^{-1}$. Covering a continuous path $\gamma : [0,1] \to X$ by finitely many balls yields a unique local frame lift $F$ with $F(0) = F_0$, agreeing with Picard iteration on $C^1$ arcs. Covering any relative homotopy $[0,1]^2 \to X$ by a grid via the Lebesgue number lemma and comparing lifts across adjacent rows proves homotopy invariance of $\tau(\gamma) = F(1)$ (for $F_0 = I$). Equivariance $w^*\Omega = \Pi(w)\Omega \Pi(w)^{-1}$ gives $\tau(w \cdot \gamma) = \Pi(w)\tau(\gamma)\Pi(w)^{-1}$, so $R_m([\gamma]) = \Pi(w)^{-1}\tau(\gamma)$ is well defined and multiplicative on $B(3,3,3)$.

\subsection{Coordinate avoidance, homotopy, and basepoint slide for Lemma~\ref{lem:surjection}}

To see that $\psi : \pi_1(Z, y_*) \to \pi_1(X/W, [y_*])$ is surjective, lift any loop in $X/W$ based at $[y_*]$ to a continuous path in $X$ with endpoints in $X^\sharp$. Approximating the path by a polynomial with the same endpoints and perturbing by a small multiple of $t(1-t)$ avoids the finitely many interior roots on the coordinate hyperplanes $x_0 x_1 x_2 = 0$ while staying inside the open set $X$, giving a relative homotopy into $X^\sharp$.

For the identification of $\varphi(S)$, the half-turn $(-1, -5+z, -5-z)$ ($z = e^{i\pi t}$, $0 \le t \le 1$) maps under $\iota$ to $\{0, 1, (5-z)^3, (5+z)^3\}$, which deforms relative to its endpoints via
\[
  125 + 75(\pm z) + (15 \pm z)\bigl((1-r)z^2 + r\bigr) \qquad (0 \le r \le 1)
\]
to the standard positive generator $\xi_3$, so it represents $\tilde{S}$. Sliding along the path
\[
  \bigl(r-1,\; -e^{i\pi r}(5-3r-z),\; -e^{i\pi r}(5-3r+z)\bigr) \qquad (0 \le r \le 1)
\]
in $X$ moves the basepoint from $y_*$ to $[x_*]$ and sends $\psi(\tilde{S})$ to $\sigma_S$.

\subsection{Completion of orbit-basis rigidity for Proposition~\ref{prop:rigidity}}

Write $S = R(S)$ and $T_i = R(T_i)$ ($i \in \Z/3\Z$), and set $j = i-1$, $k = i+1$ modulo~$3$. By Lemma~\ref{lem:gauge}, $(S^2 - dS - I)w \in \C((h))v$ for every $w$; conjugating by $ST_i$ (using $ST_i S = T_i S T_i$ and $ST_i v = \zeta_i$) gives $(T_i^2 - dT_i - I)w \in \C((h))\zeta_i$ for every $w$ and $T_i \zeta_i = T_i S T_i v = S T_i S v = \lambda \zeta_i$.

\begin{enumerate}
  \item \emph{Columns $S\zeta_i$ and $T_i \eta_i$.} By the quadratic defects, $S\zeta_i = S^2\eta_i = \eta_i + d\zeta_i + f v$ and $T_i \eta_i = T_i^2 v = v + d\eta_i + b \zeta_i$. Braiding gives $S(T_i S \zeta_i) = T_i S T_i \zeta_i = \lambda T_i S \zeta_i$, so $T_i S \zeta_i \in \C((h))v$. Expanding $T_i(S\zeta_i) = v + (d+f)\eta_i + (b + d\lambda)\zeta_i$ forces $f = -d$ and $b = -d\lambda$.
  \item \emph{Columns $T_i \eta_j$ and $T_i \kappa_-$.} Since $\Delta_0 = T_i T_j$, we have $T_i \eta_j = T_i T_j v = \kappa_+$. Setting $Y_i = \eta_k - dv + d\zeta_k$, applying $T_k$ gives $T_k Y_i = (v + d\eta_k - d\lambda\zeta_k) - d\eta_k + d\lambda\zeta_k = v = T_k T_i \kappa_-$; invertibility of $T_k$ yields $T_i \kappa_- = Y_i$.
  \item \emph{Column $T_i \zeta_j$.} Using $S T_i S = T_i S T_i$, $T_i \eta_j = \kappa_+$, $S\kappa_+ = u\kappa_-$, and $T_i \kappa_- = Y_i$, we obtain $S(T_i \zeta_j) = T_i S T_i \eta_j = u T_i \kappa_- = u(\eta_k - dv + d\zeta_k) = u S\zeta_k$; canceling $S$ gives $T_i \zeta_j = u\zeta_k$.
  \item \emph{Column $T_i \zeta_k$.} Using $\Delta_0 = T_k T_i = T_j T_k$ gives $T_k T_i \zeta_k = T_j T_k \zeta_k = \lambda T_j \zeta_k = \lambda u \zeta_i = u^{-2}\zeta_i$. Applying the quadratic defect of $T_i$ to $\zeta_j$ and substituting $T_i \zeta_j = u\zeta_k$ yields $T_i \zeta_k = u^{-1}\zeta_j + d\zeta_k + f_i \zeta_i$ for a scalar $f_i$. Applying $T_k$ (with $T_k \zeta_j = u^{-1}\zeta_i + d\zeta_j + f_k \zeta_k$, $T_k \zeta_k = \lambda\zeta_k$, and $T_k \zeta_i = u\zeta_j$) gives $u^{-2}\zeta_i = u^{-1}(u^{-1}\zeta_i + d\zeta_j + f_k\zeta_k) + d\lambda\zeta_k + f_i u\zeta_j$; comparing the $\zeta_j$-coefficients forces $u^{-1}d + f_i u = 0$, hence $f_i = -d u^{-2}$.
  \item \emph{Columns $T_i \kappa_+$ and $T_i \eta_k$.} The quadratic defects of $T_i$ on $\eta_j$ and $\kappa_-$ give $T_i \kappa_+ = \eta_j + d\kappa_+ + b_i \zeta_i$ and $T_i \eta_k = \kappa_- + d Y_i + e_i \zeta_i + d\eta_i - d T_i \zeta_k$ (expanding $T_i^2 \kappa_- = T_i(\eta_k - dv + d\zeta_k)$). Applying $T_k T_i = T_i T_j$ to $\eta_k$: the right-hand side is $T_i(T_j \eta_k) = T_i \kappa_+ = \eta_j + d\kappa_+ + b_i \zeta_i$, while the left-hand side expands via $T_k \kappa_- = Y_k = \eta_j - dv + d\zeta_j$, $T_k Y_i = v$, $T_k \zeta_i = u\zeta_j$, $T_k \eta_i = \kappa_+$, and $T_k T_i \zeta_k = u^{-2}\zeta_i$ to $\eta_j + d\kappa_+ + (d + e_i u)\zeta_j - d u^{-2}\zeta_i$. Comparing coefficients of $\zeta_j$ and $\zeta_i$ uniquely forces $e_i = -d u^{-1}$ and $b_i = -d u^{-2} = -d u \lambda$.
  \item \emph{Coefficient $\beta$ in $S\kappa_-$.} The quadratic defect of $S$ on $\kappa_+$ together with $S\kappa_+ = u\kappa_-$ yields $S\kappa_- = u^{-1}\kappa_+ + d\kappa_- + \beta v$ for a scalar $\beta$. Evaluate the $v$-coordinate of $S T_0 S \zeta_1 = T_0 S T_0 \zeta_1$. On the left-hand side, $T_0 S \zeta_1 = T_0(\eta_1 + d\zeta_1 - dv) = \kappa_- + d Y_0 - d u^{-1}\zeta_0$ (the $d T_0 \zeta_1$ and $d\eta_0$ terms cancel), and applying $S$ gives $v$-coefficient $\beta - d^2 u^{-3} - d^3 + d^2 u^{-1}$. On the right-hand side, $S T_0 \zeta_1 = u^{-1}(\eta_2 + d\zeta_2 - dv) + d(\eta_1 + d\zeta_1 - dv) - d u^{-2}(\eta_0 + d\zeta_0 - dv)$; applying $T_0$ (whose $v$-coefficients on $\eta_0, \eta_1$ are $1, -d^2$ and on the other basis vectors occurring in $S T_0 \zeta_1$, namely $\eta_2, \zeta_0, \zeta_1, \zeta_2, v$, are $0$) gives $v$-coefficient $-d^3 - d u^{-2}$. Equating the two uniquely determines $\beta = d^2 u^{-3} - d^2 u^{-1} - d u^{-2} = \bigl(d^2(1-u^2) - du\bigr)/u^3$.
\end{enumerate}

\subsection{Case verification for \texorpdfstring{$\Theta_2$}{Theta\_2} in Lemma~\ref{lem:positivity}}

Let $(x,y,z,t) \in \Z[[q]]^4$ be normalized and satisfy~(1)--(3) of Lemma~\ref{lem:positivity}, and set $\Theta_2(x,y,z,t) = (qt, qz, x, t')$ with $t' = (1-q+q^2)x - qy + z + qt$.

\smallskip
\noindent\emph{Case 1: $x_0 > 0$.} Rotating the first three coordinates gives the normalized tuple $(x', y', z', t') = (x, qt, qz, t')$, which has $x'_0 = x_0 > 0$, $y'_0 = z'_0 = 0$, $t'_0 = x_0 + z_0 \ge x'_0$, and $y'_1 = t_0 \ge x_0 = x'_0$ by~(1). With $a = y - qx$ and $b = t - x$, the new quantities in~(3) are $n' = \mathrm{ord}_q(z') = \mathrm{ord}_q(z) + 1$, $a' = y' - qx' = qb$, and $b' = t' - x' = z + q(b-a)$. If $z_0 > 0$ ($\mathrm{ord}_q(z) = 0$), then $n' = 1$, $\mathrm{ord}_q(a') \ge 1$, $\mathrm{ord}_q(b') = 0$, and $a'_1 = b_0 = t_0 - x_0 \ge z_0 = b'_0$ by~(1). If $\mathrm{ord}_q(z) = 1$, then $n' = 2$, $\mathrm{ord}_q(a'), \mathrm{ord}_q(b') \ge 1$, and $a'_1 = b_0 \ge 0$. If $\mathrm{ord}_q(z) \ge 2$, then $z_0 = z_1 = 0$, so~(2) on $(y,z,x)$ forces $y_0 = 0$ and~(3) applies to $(x,y,z,t)$ with $n = \mathrm{ord}_q(z)$: for $n = 2k$, $n' = 2k+1$, $\mathrm{ord}_q(a'), \mathrm{ord}_q(b') \ge k+1$, and $b'_k = 0$; for $n = 2k+1$, $n' = 2k+2$, $\mathrm{ord}_q(a'), \mathrm{ord}_q(b') \ge k+1$, and $a'_{k+1} = b_k \ge 0$.

\smallskip
\noindent\emph{Case 2: $x_0 = 0, z_0 > 0$.} The tuple $(x', y', z', t') = (qt, qz, x, t')$ is already normalized with $x'_0 = y'_0 = z'_0 = 0$, $t'_0 = z_0 > 0$, and degree-$1$ coefficients $x'_1 = t_0 \ge z_0$, $y'_1 = z_0$, and $z'_1 = x_1 \ge z_0$ by~(1) and~(2) on $(z,x,y)$.

\smallskip
\noindent\emph{Case 3: $x_0 = z_0 = 0, y_0 > 0$.} Relabel the input as $(z, x, y, t)$ with $x_0 > 0$ and $y_0 = z_0 = 0$, so~(3) gives $n = \mathrm{ord}_q(z) \ge 1$, $a = y - qx$, $b = t - x$. Normalizing $\Theta_2(z,x,y,t)$ by $q$ yields $(x', y', z', t^*) = (t, y, z/q, t^*)$ with $t^* = t + (a + (1-q+q^2)z)/q$. If $n = 1$, there are two positive constants $x'_0 = t_0$ and $z'_0 = z_1$, with $y'_0 = 0$, $t^*_0 = t_0 + a_1 + z_1 \ge t_0 + z_1$ (since $a_1 \ge b_0 \ge 0$), and $y'_1 = y_1 = x_0 + a_1 \ge t_0 = x'_0$. If $n \ge 2$, then $\mathrm{ord}_q(b) \ge 1$ so $t_0 = x_0$, and $a_1 \ge 0$, giving $y'_1 = x_0 + a_1 \ge t_0 = x'_0$ and $t^*_0 = t_0 + a_1 \ge t_0 = x'_0$. For~(3) on $(x', y', z', t^*)$, we have $n' = n - 1$, $a' = a - qb$, and $b' = (a + (1-q+q^2)z)/q$: for $n = 2k$, $\mathrm{ord}_q(a') \ge k$, $\mathrm{ord}_q(b') \ge k-1$, $b'_{k-1} = a_k \ge 0$ (and $a'_1 = a_1 = b'_0$ at $k=1$); for $n = 2k+1 \ge 3$, $\mathrm{ord}_q(a') \ge k+1$, $\mathrm{ord}_q(b') \ge k$, and $a'_k = 0$.

\smallskip
\noindent\emph{Case 4: $x_0 = y_0 = z_0 = 0$.} Normalizing by $q$ gives $(x', y', z', t') = (t, z, x/q, (1-q+q^2)x/q - y + z/q + t)$, with two positive constants $x'_0 = t_0$ and $z'_0 = x_1$, $y'_0 = 0$, $y'_1 = z_1 \ge t_0 = x'_0$ by~(1), and $t'_0 = t_0 + x_1 + z_1 > x'_0 + z'_0$.

\end{appendices}

\end{document}